\documentclass[11pt,letterpaper]{article}
\usepackage[margin=0.9in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Connect Four reachability without monochromatic triples},
  pdfauthor={Yan Ru Pei},
  pdfkeywords={Connect Four, reachability, constrained shuffle, NP-completeness, 3-Partition}
}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\title{Connect Four reachability without monochromatic triples}
\author{Yan Ru Pei\\[2pt]\small Independent researcher, USA}
\date{December 14, 2026\\[4pt]\small\href{https://doi.org/10.5281/zenodo.25218414}{https://doi.org/10.5281/zenodo.25218414}}

\begin{document}
\maketitle

\begin{abstract}
Can alternating drops from an empty Connect Four board produce a given position? This problem is NP-complete on explicit rectangles even when each column is nonempty and balanced between the two colors, and no three consecutive discs in any winning direction have the same color. Shuffling balanced binary words into an alternating word is NP-complete for runs of length at most two and takes linear time for runs of length one. A single auxiliary word forces the other words to spell a prescribed sequence. Scaling the encoded integers lets us add short columns without changing the answer.
\end{abstract}

\section{Which positions can arise?}

We play Connect Four on rectangles of variable width and height.
Starting from the empty board, players $a$ and $b$ alternate drops, with $a$
moving first. A disc falls to the lowest empty cell of a chosen nonfull column.
Play ends at the first horizontal, vertical or diagonal line of four consecutive
discs of one color, or when the board fills. A position is \emph{reachable}
if it occurs after some number of legal drops. The input lists every cell.
Gravity consistency means that no disc has an empty cell below it.

\begin{theorem}\label{thm:board}
Connect Four reachability is NP-complete even on gravity-consistent
boards with no monochromatic triple of consecutive discs in any winning direction and with
every column nonempty, nonfull and equally divided between the colors.
\end{theorem}

Tromp and Farnebäck report NP-hardness of Connect Four legality, crediting
Gerhard Woeginger \cite[p.~29 and reference 12 of the 2016 revision]{go}.
Cutsinger and Wylie \cite[Section~I and reference 27]{cw} attribute the
result to Woeginger and Tromp, dating it to 2000 and citing a personal
communication in 2023. We give an explicit reduction with the restrictions
in Theorem~\ref{thm:board}. Other work on reachability includes the
PSPACE-completeness of retrograde reachability in generalized chess
\cite[Section~3]{chess} and Folster's counts of Connect Four positions
in a model with unbounded height and no winning rule \cite{folster}.

Read each column from bottom to top as a binary word. A
\emph{shuffle} of a list of words interleaves all their letters in order within each word. On a board obeying
gravity with equal total counts and no winning line, reachability means
exactly that its columns have a shuffle in $(ab)^*$. Each history gives
such a shuffle. Conversely, drop each letter in its column of origin.
The disc lands in its intended cell and any earlier winning line would
persist in the given position.

A \emph{balanced} word has as many $a$'s as $b$'s. A \emph{run} is a maximal block of one letter.

\begin{theorem}\label{thm:shuffle}
Deciding whether balanced binary words have a shuffle in $(ab)^*$
is NP-complete even if runs have length at most two and all but one
word have the form $(aab)^x(abb)^x$ for positive integers $x$.
With runs of length at most one, the problem takes linear time.
\end{theorem}

Warmuth and Haussler encode sizes by $a^x b^x$ and test for a prescribed
shuffle by grouping whole items into bins
\cite[Lemmas~3.1--3.2 of the 1981 report]{wh}.
Amarilli and Paperman introduce a filter word to force such a target in
an alternating shuffle \cite[Definition~3.3 and Theorems~3.5--3.6]{ap}.
Correia proves hardness for a family of finite stars including $(ab)^*$
and uses scaled items and their prefix balances
\cite[Theorem~1.2 and equation~(1.1)]{correia}.
The long single-color runs in these reductions can already form
winning lines. We replace them with short mixed blocks and force
one letter per double run of a filter. A bound on the distance to the
nearer end of each item lets us add the short columns needed to fill
the bottom two rows.

\section{Forcing a shuffle with short runs}

\begin{lemma}\label{lem:filter}
For any balanced word $g$ starting with $a$ and ending with $b$, one
can construct in linear time a balanced word $F(g)$ starting with $abb$
whose runs have length at most two. Given other words of total length
$|g|$, they have a shuffle equal to $g$ if and only if adjoining $F(g)$
allows a shuffle in $(ab)^*$.
\end{lemma}

\begin{proof}
For each letter of $g$ in order, write two copies of its opposite.
Between consecutive identical pairs insert a singleton of the other
color. Prepend $a$ and append $b$. For instance, $g=aabb$ gives
\[
 F(g)= a\,bb\,a\,bb\,aa\,b\,aa\,b .
\]
The endpoint letters are singletons, and the only equal adjacencies
are the $|g|$ designated pairs. Each pair needs a letter between its
members in any alternating shuffle. These gaps are disjoint, and there
are exactly $|g|$ other letters. Hence each gap receives exactly one
letter, necessarily the corresponding letter of $g$. Conversely, filling
just these gaps with $g$ gives an alternating word starting in $a$ and
ending in $b$. This also proves that $F(g)$ is balanced, by subtracting
the counts in $g$ from those in the alternating word.
\end{proof}

We reduce from unary \textnormal{\textsc{3-Partition}}, using strong NP-completeness
\cite[pp.~96, 99, Theorem~4.4]{gj}. There are $n=3m$ indexed positive
integers $x_i$ with $m\ge 1$, a positive integer target $B$, and
\[
 B/4<x_i<B/2,\qquad \sum_{i=1}^n x_i=mB .
\]
The task is to partition the indices into $m$ triples of sum $B$ each.
Malformed inputs may be sent to the single word $aabb$, or to the board
with that one column and one empty cell above it. Both are negative
instances satisfying the respective restrictions.

For a positive integer $t$ and a binary word $v$, write
\[
 W(t)=(aab)^t(abb)^t,\qquad
 \delta(v)=|v|_a-|v|_b ,
\]
where $|v|_c$ counts occurrences of $c$. The two halves of $W(t)$
respectively gain and lose one unit of balance per block of three.

\begin{lemma}\label{lem:bins}
Choose balanced words $p_1,\ldots,p_n$ and a list of extra balanced words
$q_1,\ldots,q_r$, allowing empty words. Let $U$ be any fixed shuffle
of all the $p_i$ and $q_j$, let $D=|U|$, and put $S=D+1$. The words
\[
 p_i W(Sx_i)\quad(1\le i\le n),\qquad q_j\quad(1\le j\le r)
\]
have a shuffle equal to $g=U W(SB)^m$ if and only if the
\textnormal{\textsc{3-Partition}} instance is positive.
\end{lemma}

\begin{proof}
Given a partition, first produce $U$. For each triple, read the first
halves of its three remaining words in succession and then their second
halves. This produces one copy of $W(SB)$ per triple.

Conversely, fix a shuffle producing $g$. Consider the cut after $U$ and
$k$ copies of $W(SB)$ for $0\le k\le m$. From each $W(Sx_i)$ the
shuffle has read a prefix $v_i$, possibly empty. For any prefix $v$
of $W(t)$ we have
\begin{equation}\label{eq:distance}
 \min\{|v|,6t-|v|\}\le 3\delta(v).
\end{equation}
In the first half, each full block contributes one and an unfinished
block contributes at least its length divided by three. For the second
half, reverse the unread suffix and exchange $a$ and $b$. The result is
a prefix of $(aab)^t$ of balance $\delta(v)$, proving the other case.

At the cut the target has balance zero. The letters already used from the
$p_i$ and $q_j$ contribute at worst $-D$, so
$\sum_i\delta(v_i)\le D$. Let $J_k$ contain the indices with
$|v_i|\ge 3Sx_i$. Round the prefix lengths of these indices up to
$6Sx_i$ and the others down to zero. By \eqref{eq:distance} the total
absolute rounding error is at most $3D$. Of the $D$ letters from the
$p_i$ and $q_j$, some number $e$ between zero and $D$ have been read.
Since $\sum_i |v_i|=D+6SkB-e$, it follows that
\[
 \left|6S\sum_{i\in J_k} x_i-6SkB\right|\le 4D<6S .
\]
The difference is a multiple of $6S$, so $\sum_{i\in J_k}x_i=kB$.
The sets $J_k$ are nested because the prefix lengths never decrease.
By positivity $J_0$ is empty and $J_m$ contains every index. Each
successive difference has sum $B$, hence exactly three indices by
the strict size bounds.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:shuffle}]
Use Lemma~\ref{lem:bins} with empty initial words and no extra words.
Then $S=1$ and $g=W(B)^m$. The item words have total length $|g|$,
so Lemma~\ref{lem:filter} gives the required reduction by adjoining
$F(g)$. All these words are balanced with runs of length at most two.
The construction takes time linear in the unary input size. A sequence
of origin indices certifies a shuffle in polynomial time.

For the run bound of one, each nonempty word is a positive power of
$ab$ or $ba$. A nonempty shuffle in $(ab)^*$ requires a word starting
with $a$. This suffices. Insert all powers of $ba$ in succession between
the first two letters of one such word, and concatenate the remaining
powers of $ab$. The empty shuffle is also accepted.
\end{proof}

\section{Filling every column}

If empty columns are allowed, one between each pair of words in
Theorem~\ref{thm:shuffle} already prevents every nonvertical triple.
Short occupied columns require more care. They can contribute letters
at arbitrary times during play, which is why Lemma~\ref{lem:bins} allows
the $D$ letters to occur anywhere in a successful shuffle.

\begin{proof}[Proof of Theorem~\ref{thm:board}]
Use Lemma~\ref{lem:bins} with $p_i=ab$ and three extra words $ab,ba,ba$
for each index. Choose
\[
 U=(ab\,ab\,ba\,ba)^n,\qquad D=8n,\qquad S=8n+1.
\]
Form $n$ consecutive groups of four columns, in index order, followed
by a single rightmost column. Their bottom-to-top words are
\[
 \underbrace{ab\,W(Sx_i),\quad ab,\quad ba,\quad ba}_{\text{group }i}
 \qquad\text{and finally}\qquad F\bigl(U W(SB)^m\bigr).
\]
The target begins in $a$ and ends in $b$, is balanced, and has length
$D+6SmB$, exactly the total length outside the final column. By the
two lemmas and the shuffle characterization of reachability, it remains
to check the board geometry.

Every column is balanced, has at least two discs, and avoids vertical
triples. Choose the board height one larger than the tallest column.
The first two rows from the bottom are
\[
 (aabb)^n a,\qquad (bbaa)^n b .
\]
Neither has a monochromatic triple. The columns reaching row three
are four places apart, excluding horizontal triples higher up and
diagonal triples using two or more rows above row two.

Any remaining diagonal triple runs from row three to row one.
In an item column the third disc is $a$. Looking down to the right,
the adjacent disc in row two is $b$. Looking down to the left, when
both cells exist, the disc two columns away in row one is $b$.
In the final column the third disc is $b$ by Lemma~\ref{lem:filter},
and its neighbor down to the left is $a$. This exhausts the directions.

The width is $4n+1$ and the height is $O(D+SmB)$, since the filter
has length at most three times the target length plus two. The explicit
rectangle therefore has polynomial size in the unary input. A move list
certifies reachability in polynomial time.
\end{proof}

The same construction works if three in a row wins. The complexity
of deciding whether the player to move can force a win in generalized
Connect Four is a separate question.

\end{document}